\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in,top=.96in,bottom=.94in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false]{hyperref}
\definecolor{ink}{HTML}{152638}
\definecolor{sea}{HTML}{005D59}
\definecolor{lightink}{HTML}{455C68}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Measurement geometry and prediction with limited entanglement},pdfauthor={Ryan Werner Bastek}}
\newcommand{\C}{\mathbb C}

\newcommand{\I}{\mathbb I}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}[1]{\lVert #1\rVert_{\rm op}}
\newcommand{\nuc}[1]{\lVert #1\rVert_*}
\newcommand{\fn}[1]{\lVert #1\rVert_{\rm F}}
\newcommand{\sch}[1]{\lVert #1\rVert_{\rm Sch}}
\newcommand{\snum}{\operatorname{SN}}

\newcommand{\pa}[1]{\par\medskip\noindent{\bfseries\color{sea}#1.}\enspace}
\newcommand{\secx}[1]{\clearpage\section{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheoremstyle{statement}{8pt}{6pt}{\itshape}{}{\bfseries\color{sea}}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\begin{document}
\color{ink}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Measurement geometry and prediction\\[4pt] with limited entanglement\par}
\vspace{8pt}
{\large Ryan Werner Bastek}\par
{\small\href{https://orcid.org/0009-0006-1988-7715}{ORCID 0009-0006-1988-7715}\quad $\cdot$\quad January 4, 2027}
\end{center}

\begin{abstract}
A source distributes a bipartite state before a fair choice between two orthonormal bases. One party measures in the chosen basis. The other learns the choice and makes one guess at the outcome. For every Schmidt number bound $k$ up to the basis dimension, we prove that projective guesses on a $k$-dimensional system attain the optimum when the state is also optimized. The maximum success probability is $(1+\mu_k)/2$, where $\mu_k$ is the largest Schur multiplier norm of a $k$-by-$k$ submatrix of the basis change. Unequal setting probabilities can give general measurements a strict advantage. The proof uses a column deletion lemma that accounts for every possible guessing measurement. For two mutually unbiased bases and a qubit predictor, a single extremal phase statistic determines the score. Six is the first dimension in which this task distinguishes mutually unbiased pairs. The same accuracy can require Schmidt number two for the Fourier pair and three for the Tao pair.
\end{abstract}
\section{One guess after the basis is announced}
What physical difference can there be between inequivalent pairs of complementary observables? McNulty and Weigert raise this question in Problem~10.11 of their review \cite{mw}. We give one operational answer. Fix the accuracy with which an observer must predict one outcome after learning the choice of basis. The minimum Schmidt number of a state shared before that choice can depend on which complementary pair is available.

Take Alice's first basis to be the standard basis of $\C^6$. Let her second be either the Fourier basis or the columns of Tao's matrix. Preparing any vector of one basis and measuring in the other gives probability $1/6$ for each outcome in both experiments. Bob shares a state with Alice. He learns her basis and, without learning her outcome, returns one label. How much entanglement is needed to be right at least $78.5\%$ of the time?
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Second basis & Best with $\snum\le 1$ & Best with $\snum\le 2$ & Minimum $\snum$ for $78.5\%$\\
\midrule
Fourier & $70.412\%$ & $78.868\%$ & $2$\\
Tao & $70.412\%$ & $77.884\%$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Here $\snum$ denotes Schmidt number. The percentages are rounded theoretical optima. Section~\ref{sec:example} gives the interval of targets for which the two costs differ.

The restriction to a single guess matters. The two pairs already have different possible outcome supports \cite[Fig.~14]{kd}. Section~\ref{sec:tasks} shows how lists of guesses reveal this distinction even with product states. With one guess, the product-state scores agree. The distinction arises at the next Schmidt number, even when Bob may use a qubit measurement with six possible outcomes.

\secx{The optimization problem}\label{sec:model}
Fix $d\ge2$. Let $e=(e_i)_{i=1}^d$ and $f=(f_j)_{j=1}^d$ be orthonormal bases of $\C^d$, and set $U_{ij}=e_i^* f_j$. The state $\rho$ on $\C^d\otimes\mathcal H_B$ is prepared independently of the uniform setting. Write $P_i=e_i e_i^*$ and $Q_j=f_j f_j^*$. Bob's two positive operator-valued measures (POVMs) are $(N_i)$ and $(L_j)$, with positive effects summing to the identity for each setting. All trials count. The two match probabilities are
\[
 p_e=\sum_i\tr[\rho(P_i\otimes N_i)],\qquad
 p_f=\sum_j\tr[\rho(Q_j\otimes L_j)] .
\]
The Schmidt number $\snum(\rho)$ is the least $k$ for which $\rho$ is a convex combination of pure states of Schmidt rank at most $k$. Dimensions are finite, with no prescribed bound on Bob's physical dimension. Define
\begin{equation}
 S_k(U)=\max_{\snum(\rho)\le k,\,N,L}\frac{p_e+p_f}{2},\qquad
 a_k(U)=2S_k(U)-1. \label{eq:game}
\end{equation}
The trusted marginal is unrestricted. For a target $s\in[0,1]$ the resource of interest is $\min\{k:S_k(U)\ge s\}$. A maximally entangled state of rank $d$ gives $S_d=1$. We can restrict to a pure state because the score for fixed POVMs is linear in $\rho$. The same upper bounds hold if Bob knows a classical label for the component.

\pa{Two matrix norms}
For a square matrix $W$ write $\nuc W$ for the sum of its singular values and define its Schur multiplier norm by
\[
 \sch W=\max_{\op V\le1}\op{W\circ V},
\]
where $\circ$ denotes entrywise multiplication. We may take $V$ unitary. Indeed, in a singular value decomposition of a contraction, the diagonal of singular values is a convex combination of diagonal sign matrices. For $1\le k\le d$ set
\begin{equation}
 \mu_k=\max_{|I|=|J|=k}\sch{U_{I,J}},\qquad
 M_k=\max_{|I|=|J|=k}\frac{\nuc{U_{I,J}}}{k}.\label{eq:defs}
\end{equation}
Row and column sets may differ. We suppress dependence on $U$ when convenient.

\begin{thm}[Exact prediction score]\label{th:reduction}
For every pair of orthonormal bases and every $1\le k\le d$,
\begin{equation}
 \boxed{\displaystyle S_k(U)=\frac{1+\mu_k}{2}.}\label{eq:exact}
\end{equation}
The optimum is attainable on $\C^d\otimes\C^k$ with projective guessing measurements, each using $k$ labels. Moreover,
\[
 M_k\le a_k=\mu_k\le\min\{1,\sqrt k\max_{i,j}|U_{ij}|\}.
\]
\end{thm}
\noindent Thus the entire cost curve is determined by a finite family of matrix norms. The source state is optimized jointly with the two measurements. With the source fixed, nonprojective measurements can be necessary even for equal priors, as the state in Section~\ref{sec:tasks} illustrates.

\secx{From general guessing measurements to orthonormal sets}\label{sec:proof}
\pa{The score matrix}
We use the support reduction in Rodgers \cite[Appendix A]{rodgers}. Fix a pure state of Schmidt rank $r\le k$ and compress Bob's POVMs to its Schmidt support. For either basis the unnormalized conditional vectors $z_i$ span that support. Given an optimal POVM, replace its effects by
\[
  N_i'=\frac{N_i z_i z_i^*N_i}{z_i^*N_i z_i},
\]
with value zero for a zero denominator. Then $0\le N_i'\le N_i$ and success is unchanged. A nonzero residual $\I-\sum_i N_i'$ would have positive expectation on some $z_i$. Assigning it to that label would improve the optimum. Thus the new effects sum to the identity.

Write the two families as $E_i E_i^*$ and $F_j F_j^*$ for the columns of matrices $E,F$ with orthonormal rows. Extend each matrix to $k$ orthonormal rows, embedding the state in its first $r$ coordinates. This preserves all scores. Conversely, any such matrices give POVMs on $\C^k$. With $r_i=\|E_i\|^2$, $s_j=\|F_j\|^2$ and $B=U\circ(E^*F)$, we have
\begin{equation}
 1+a_k=\max_{EE^*=FF^*=\I_k}\lambda_{\max}
 \begin{pmatrix}\diag r&B\\ B^*&\diag s\end{pmatrix}.\label{eq:gram}
\end{equation}
Indeed the block matrix is the Gram matrix of the columns $e_i\otimes E_i$ and $f_j\otimes F_j$. The sum of their outer products is the score operator for $p_e+p_f$. Maximizing over the state gives its largest eigenvalue. Compactness gives attainment.

\pa{The elementary bounds}
Both norm lists lie in $[0,1]^d$ and have sum $k$. Write $c=\max|U_{ij}|$ and $t=c\sqrt k$. Since $FF^*=EE^*=\I_k$,
\begin{equation}
 \sum_j |B_{ij}|^2\le c^2 r_i,\qquad
 \sum_i |B_{ij}|^2\le c^2 s_j,\qquad \fn B\le t.\label{eq:row}
\end{equation}
The diagonal blocks are bounded by the identity, so $a_k\le t$. This is the overlap bound of \cite[Prop.~6.5 and Sec.~10.4]{rodgers}.

For any $W=U_{I,J}$ take $E_I=\I_k$, $F_J=V$ unitary and all other columns zero. On the active labels the Gram matrix has identity diagonal blocks and cross block $W\circ V$. This proves $a_k\ge\mu_k$. If $W=V_0|W|$ is a polar decomposition with $V_0$ unitary, choose $V=\overline{V_0}$ and test the cross block on the two constant unit vectors. The resulting scalar is $\tr(V_0^*W)/k=\nuc W/k$, proving $\mu_k\ge M_k$.

What can a general measurement gain by spreading its weight over extra labels? It may increase the cross term in \eqref{eq:gram}. But any column of squared norm less than one also reduces the corresponding diagonal entry. The next lemma bounds how much the cross term can grow in terms of this same deficit. We will use it twice, once for each setting.

\pa{Computing the optimum}
The Schur multiplier norm is also the factorization norm $\gamma_2$. By \cite[Thm.~1.1]{gamma}, $\sch W$ is the least $t$ admitting a positive semidefinite block matrix $\left(\begin{smallmatrix}A&W\\W^*&D\end{smallmatrix}\right)$ with all diagonal entries equal to $t$. Thus $\mu_k$ can be computed by solving a semidefinite program for each of $\binom dk^2$ submatrices. The enumeration can grow exponentially. See also \cite{schur} for the real sign-matrix setting.

\secx{Removing an extra guessing outcome}\label{sec:deletion}
Call a $k$-by-$d$ matrix $E$ with $EE^*=\I_k$ a Parseval frame. It is projective if its nonzero columns form an orthonormal basis. The following special case of the column estimate in \cite{disc} has a short independent proof. The denominator is chosen to match the diagonal deficit in the score matrix.

\begin{lem}[Column deletion]\label{lem:delete}
For arbitrary vectors $z_i\in\C^k$,
\begin{equation}
 \max_{EE^*=\I_k}\sum_i\frac{|z_i^*E_i|^2}{2-\|E_i\|^2}
 =\max_{V\ {\rm projective}}\sum_i|z_i^* V_i|^2.\label{eq:delete}
\end{equation}
\end{lem}
\begin{proof}
Write $J$ for the objective on the left. Choose a maximizing $E$ with the fewest nonzero columns. Put $r_i=\|E_i\|^2$, $b_i=z_i^*E_i/(2-r_i)$ and $t_i=|b_i|^2$. For any frame $F$, completing squares gives
\[
 J(F)\ge\sum_i\big(2\Re(\overline b_i z_i^* F_i)-(2-\|F_i\|^2)t_i\big)
\]
with equality term by term at $F=E$. Thus $E$ maximizes the expression on the right with the $b_i$ fixed. The derivative of $EE^*$ is onto the Hermitian matrices, as the variation $DE/2$ gives derivative $D$ for every Hermitian $D$. A Hermitian multiplier $\Lambda$ therefore satisfies
\[
 \Lambda E_j=b_j z_j+t_j E_j,\qquad E_j^*\Lambda E_j=2t_j .
\]

If any squared norm lies strictly between zero and one, choose such an index $i$ with smallest $t_i$. Write $r=r_i$, $p=1-r$, $s=\sqrt p$ and $h=1/[s(1+s)]$. Set $F_i=0$ and for $j\ne i$ put
\[
 F_j=(\I-E_iE_i^*)^{-1/2}E_j=E_j+hE_i E_i^* E_j .
\]
Since the surviving columns had frame operator $\I-E_iE_i^*$, this gives $FF^*=\I$.

The deleted term costs exactly $(2-r)t_i$. Apply the quadratic bound only on the surviving indices. Their linear change is
\[
 2\Re\sum_{j\ne i}(\Lambda E_j)^*(F_j-E_j)
 =2h\Re\tr\big(\Lambda E_i E_i^*(\I-E_i E_i^*)\big)=4hpt_i .
\]
Only columns with $0<r_j<1$ can have $E_i^*E_j\ne0$ for $j\ne i$. Indeed a unit column is orthogonal to all others. Thus the quadratic change is at least
\[
 h^2r\sum_{j\ne i}t_j|E_i^*E_j|^2
 \ge h^2r^2pt_i ,
\]
using $\sum_{j\ne i}|E_i^*E_j|^2=rp$. Hence $J(F)-J(E)\ge[4hp+h^2r^2p-(1+p)]t_i=2s(1-s)t_i/(1+s)\ge0$. This contradicts minimal support even when $t_i=0$. Thus all squared norms are zero or one, as claimed.
\end{proof}

\secx{Why projective guesses suffice}\label{sec:round}
\begin{proof}[Completion of Theorem~\ref{th:reduction}]
Take the frames $E,F$ of \eqref{eq:gram}. For vectors $x,y\in\C^d$ put
\[
 X=\|x\|^2,\quad Y=\|y\|^2,\quad
 P=\sum_i(1-r_i)|x_i|^2,\quad Q=\sum_j(1-s_j)|y_j|^2.
\]
Fix $F,y$ and set $z_i=\sum_j U_{ij}y_j F_j$, so $(By)_i=E_i^*z_i$. Weighted Cauchy--Schwarz followed by Lemma~\ref{lem:delete} gives
\begin{align*}
 |x^*By|^2
 &\le (X+P)\sum_i\frac{|E_i^*z_i|^2}{2-r_i}\\
 &\le (X+P)\max_{V\ {\rm projective}}\sum_i|V_i^*z_i|^2\\
 &=(X+P)\max_{\substack{V\ {\rm projective}\\\|u\|=1}}|u^*[U\circ(V^*F)]y|^2 .
\end{align*}
For each $V,u$, apply the same argument to $F$ with the roles reversed, using $U^*$ and the conditional vectors $\sum_i\overline{U_{ij}}u_iV_i$. This supplies the factor $Y+Q$ and replaces $F$ by a projective frame $W$. On the selected labels $V^*W$ is unitary. Consequently
\begin{equation}
 |x^*By|\le \mu_k\sqrt{(X+P)(Y+Q)}.\label{eq:bound}
\end{equation}
The quadratic form of the full Gram matrix is at most
\begin{equation}
 X+Y-P-Q+2|x^*By|\le
 (1+\mu_k)(X+Y)-(1-\mu_k)(P+Q).\label{eq:penalty}
\end{equation}

Since $\mu_k\le1$ by the projective construction, this proves $a_k\le\mu_k$.
\end{proof}

\pa{Equality on the occupied support}
Compress an optimal pure strategy to its rank $r\le k$. It is also optimal at cap $r$. If $\mu_r<1$, equality in \eqref{eq:penalty} at cap $r$ forces $P=Q=0$. Apply the adjoint of the matrix of score columns to the optimal state to obtain a top Gram eigenvector. Its coordinates are the success amplitudes. Every nonzero compressed effect has positive success, since the reduction in Section~\ref{sec:proof} preserves each optimal effect. Thus every nonzero column has norm one. If $\mu_r=1$, each measurement predicts perfectly. Each nonzero conditional vector is a unit-eigenvalue vector of its matching effect. By the same rank-one reduction all nonzero compressed effects are again rank-one projections.

\pa{Unequal priors}
For positive priors $\alpha+\beta=1$, let $\lambda=(1+\sqrt{(\alpha-\beta)^2+4\alpha\beta\mu_k^2})/2$. If $\lambda\le2\min(\alpha,\beta)$, the optimum is $\lambda$. For mutually unbiased bases this result sharpens the weighted bound of Rodgers \cite[Prop.~6.5]{rodgers} by replacing $k/d$ with $\mu_k^2$. The improvement is strict when $\mu_k^2<k/d$.

The weighted Gram matrix has cross block $\sqrt{\alpha\beta}B$. Apply \eqref{eq:bound} and evaluate the matrix with diagonal $\alpha,\beta$ and off-diagonal $\sqrt{\alpha\beta}\mu_k$ on $(\sqrt{X+P},\sqrt{Y+Q})$. Its largest eigenvalue is $\lambda$. Thus the weighted form is bounded by
\[
 \lambda(X+Y+P+Q)-2(\alpha P+\beta Q)\le\lambda(X+Y).
\]
Projective guesses attain $\lambda$. The sharper column estimate of \cite{disc} replaces $P,Q$ in \eqref{eq:bound} by $C_k P,C_k Q$, with $C_k=\sqrt{k+1}/(\sqrt{k+1}+2)$. The same calculation then requires only $C_k\lambda\le(1+C_k)\min(\alpha,\beta)$. Section~\ref{sec:tasks} gives a strict advantage for sufficiently biased choices.

\secx{Which phases matter for a qubit?}\label{sec:phase}
Now suppose $d\ge2$ and the bases are mutually unbiased, so $H=\sqrt d\,U$ is a complex Hadamard matrix. Its entries have modulus one and its rows are orthogonal. Write
\[
 \mathcal L(H)=\{H_{ij}H_{i'j'}\overline{H_{ij'}H_{i'j}}:i,i',j,j'\in\{1,\ldots,d\}\},
 \qquad m(H)=\tfrac12\max_{z\in\mathcal L(H)}|1-z|.
\]
This is the Haagerup set \cite[Eq.~(11)]{tz}. Rephasing the basis vectors cancels in each product. Permutations merely reorder the products. Thus the statistic uses relative phases independent of these choices of convention.

\begin{thm}[Exact qubit score]\label{th:phase}
For any mutually unbiased pair,
\begin{equation}
  2S_2(U)-1=M_2=\sqrt{\frac{1+m(H)}{d}},\qquad
  \frac{\sqrt3}{2}\le m(H)\le1.\label{eq:phase}
\end{equation}
The upper endpoint holds exactly when $H$ has a two-by-two Hadamard submatrix. The lower endpoint holds exactly when row and column rephasing can make every entry a cube root of unity (Butson type $BH(d,3)$).
\end{thm}
\begin{proof}
By Theorem~\ref{th:reduction}, it suffices to calculate $\mu_2$. Rephase any two-by-two submatrix of $U$ to $W=d^{-1/2}\bigl(\begin{smallmatrix}1&1\\1&z\end{smallmatrix}\bigr)$. For a unitary $V$ of order two the two rows of $W\circ V$ have norm $1/\sqrt d$. The modulus of their inner product is $|1-z|\,|V_{11}V_{21}|/d$ by row orthogonality of $V$. Its maximum is $|1-z|/(2d)$, attained when all $|V_{ij}|=1/\sqrt2$. Therefore
\[
 \sch W^2=(1+|1-z|/2)/d=\nuc W^2/4 ,
\]
where the last identity follows from $\nuc W^2=\fn W^2+2|\det W|$. Maximizing proves the formula. The value $m=1$ requires and suffices for $z=-1$.

For distinct rows take the ratios $H_{ij}\overline{H_{i'j}}$ as $j$ varies. Their centroid is zero. By the planar convex hull theorem, two antipodal points or a triangle among them contains the origin in its convex hull. In the triangle case every consecutive arc has length at most $\pi$, and some arc has length at least $2\pi/3$. Thus a pair of ratios has chord length at least $\sqrt3$. This gives the lower bound.

If equality holds, each such triangle is equilateral. Any further point on the circle outside its three vertices has distance greater than $\sqrt3$ from some vertex. Rephase the first row and column to ones and compare every other row to the first. The three possible ratios then include $1$ and are exactly the cube roots. Conversely, cube-root entries allow no larger chord.
\end{proof}

\pa{Fourier matrices in every dimension}
For $H=\sqrt d\,F_d$, with $(F_d)_{rs}=d^{-1/2}\exp(2\pi\mathrm i\,rs/d)$, the products in $\mathcal L(H)$ run over all $d$th roots of unity. The farthest from $1$ is $-1$ for even $d$ and one of the two roots nearest $-1$ for odd $d$. Thus
\[
 m(\sqrt d\,F_d)=
 \begin{cases}
 1,&d\text{ even},\\
 \cos(\pi/(2d)),&d\text{ odd}.
 \end{cases}
\]
In odd dimensions the optimal score falls strictly below the overlap bound, although the difference tends to zero as $d$ grows.

\secx{Identical transition probabilities, different resource costs}\label{sec:example}
Write $F_d$ for the normalized Fourier matrix, indexed from zero. With $\omega=\exp(2\pi\mathrm i/3)$, let $T$ be the normalized Tao matrix \cite{tao},
\[
 T_{ij}=\omega^{A_{ij}}/\sqrt6,\qquad
 A=\begin{pmatrix}
 0&0&0&0&0&0\\
 0&0&1&1&2&2\\
 0&1&0&2&2&1\\
 0&1&2&0&1&2\\
 0&2&2&1&0&1\\
 0&2&1&2&1&0
 \end{pmatrix}.
\]
Each difference of distinct rows modulo three contains each residue twice, proving unitarity. The moduli of all entries of $F_6$ and $T$ coincide. Rows $0,1$ and columns $0,3$ of $F_6$ give a Hadamard submatrix after rescaling. The entries of $\sqrt6\,T$ are cube roots. Theorem~\ref{th:phase} gives
\begin{equation}
 S_2(F_6)=\frac{1+1/\sqrt3}{2},\qquad
 S_2(T)=\frac12\left(1+\frac{1+\sqrt3}{2\sqrt6}\right).\label{eq:example}
\end{equation}
The common product-state optimum is $(1+1/\sqrt6)/2$. In $T$, rows $0,1,2$ and columns $0,3,5$ give a rescaled $F_3$. Its three singular values are $1/\sqrt2$, so the bounds of Theorem~\ref{th:reduction} coincide at $S_3(T)=(1+1/\sqrt2)/2$.

\begin{cor}\label{cor:23}
For every target $S_2(T)<s\le S_2(F_6)$ the minimum Schmidt numbers are exactly two for $F_6$ and three for $T$. The upper value of $S_2$ among all unbiased pairs in dimension six is attained exactly by the $H_2$-reducible matrices in Karlsson's sense. The minimum is attained only by Tao's matrix up to permutations and rephasing of rows and columns.
\end{cor}
\noindent The second assertion uses Karlsson's characterization by a single order-two Hadamard submatrix \cite[Theorem~4]{karlsson}. Section~\ref{sec:minimum} proves uniqueness at the lower endpoint.

\pa{How to attain the target}
For Fourier, use the indicated two rows and columns in the projective construction of Section~\ref{sec:proof}. For Tao, use the three rows and columns giving the Fourier matrix of order three. In each case take the conjugate polar factor as Bob's second basis on those labels and a top eigenstate of the sum of the two score operators. To attain any target in the interval exactly, Bob can replace his answer by a uniform guess with probability $(S-s)/(S-1/6)$, where $S$ is the score before replacement.

\pa{How much the phase changes the bound}
For two mutually unbiased settings, the steering bound in \cite[Eqs.~(5)--(6)]{designolle}, divided by two to give a mean, is
\[
 S_k\le(1+1/\sqrt d)\frac{\sqrt k}{1+\sqrt k}.
\]
At $d=6$, $k=2$, this gives $82.493\%$. The overlap bound of Rodgers \cite{rodgers} already lowers this to $78.868\%$. Equation~\eqref{eq:example} proves that Fourier attains this bound and that Tao falls short by about $0.984$ percentage points. The practical value of this gap depends on measurement precision and noise.

\secx{The first distinguishing dimension}\label{sec:minimum}
It is useful to distinguish two questions. Can the unrestricted score tell two inequivalent pairs apart at any Schmidt number? Can the entire collection of scores with restrictions on the guesses do so? Here we address the first question for mutually unbiased pairs. Section~\ref{sec:recovery} considers the second.

\begin{prop}
Dimension six is the smallest dimension in which the function $k\mapsto S_k$ differs between two mutually unbiased pairs. In dimension four every such pair has the same four values,
\[
 S_1=\frac34,\qquad S_2=\frac{1+1/\sqrt2}{2},\qquad S_3=\frac{11}{12},\qquad S_4=1 .
\]
\end{prop}
\begin{proof}
Permuting rows and columns or multiplying them by phases leaves all scores unchanged. In orders two, three and five there is only one equivalence class of complex Hadamard matrices in each order \cite[Secs.~5.2, 5.3 and 5.5]{tz}.

In order four, take the four ratios $z_j$ between corresponding entries of two distinct rows. They are unimodular and sum to zero. Their third elementary symmetric function is $(\prod_j z_j)\overline{\sum_j z_j}=0$. Hence the monic polynomial with these four roots is even, and the ratios occur in opposite pairs. Theorem~\ref{th:phase} now gives the stated $S_2$. The codimension-one calculation in Section~\ref{sec:spectrum} gives $S_3$. The other two values follow from Theorem~\ref{th:reduction}. Equation~\eqref{eq:example} supplies the dimension-six separation.
\end{proof}
\noindent In particular the unrestricted task does not distinguish the inequivalent pairs on two qubits discussed in \cite[Problem~10.11]{mw}.

\pa{A direct proof of uniqueness at the minimum}
By Theorem~\ref{th:phase} a minimizer in order six can be dephased to a cube-root matrix. For this classification see also \cite[Lemma~3]{huang}. We give a direct argument. Write the exponents as $0,\pm1$, with the first row and column zero. Orthogonality makes each remaining row and column contain two of each symbol. Permute the trailing five columns so that the second zero in each remaining row lies on the diagonal of the trailing block $A$.

Two rows of $A$ agree in exactly one position, since the full rows agree twice including the first column. For rows $i,j$ this agreement occurs outside columns $i,j$. On the other three columns the rows therefore disagree twice. Their counts of $+1$ there have the same parity. These counts are $2-\mathbf1_{\{A_{ij}=1\}}$ and $2-\mathbf1_{\{A_{ji}=1\}}$, so they agree. Thus $A$ is symmetric. Its $+1$ entries describe a simple graph of degree two on five vertices, necessarily a five-cycle. This gives Tao's pattern up to simultaneous permutation. The supplementary enumeration independently finds $12$ cycles and $12\cdot5!=1{,}440$ ordered dephased matrices.

\pa{Other restrictions on saturation}
We use the equality criterion in Section~\ref{sec:stable}. Let $d/2<k<d$. Every $k$-by-$k$ submatrix $W$ of a $d$-by-$d$ unitary has singular value one. Indeed $WW^*=\I_k-TT^*$ with $T$ of size $k$ by $d-k$. Hence for an unbiased pair the singular values cannot all equal $\sqrt{k/d}$, and $a_k<\sqrt{k/d}$. For the Fourier matrix of prime order the inequality is strict for every $1<k<d$. Two distinct selected rows could be orthogonal on a proper nonempty column set only if a proper nonempty sum of distinct $d$th roots of unity vanished. This contradicts the minimal polynomial $1+x+\cdots+x^{d-1}$ of a primitive root. See \cite{herr} for the general Fourier submatrix problem.

\secx{Optimal qubit states and the codimension-one case}\label{sec:spectrum}
The score determines more than the least Schmidt number at the two-dimensional optimum. It also constrains the entanglement spectrum of each optimal pure state.

\begin{prop}\label{prop:spectrum}
For mutually unbiased bases in dimension $d\ge 2$, every pure strategy attaining $S_2(U)$ at Schmidt rank at most two has rank two. On the Schmidt support both guessing measurements are projective with two nonzero labels. Let $W$ be the selected two-by-two submatrix and $\sigma_1,\sigma_2$ its singular values. The two eigenvalues of Bob's reduced state are
\begin{equation}
 \frac{1+\sigma_1}{2(1+\mu_2)},\qquad
 \frac{1+\sigma_2}{2(1+\mu_2)}.\label{eq:spectrum}
\end{equation}
They are equal exactly at the upper endpoint of Theorem~\ref{th:phase}.
\end{prop}
\begin{proof}
By \eqref{eq:phase} the optimum exceeds $S_1$. The state therefore has rank two. The equality argument in Section~\ref{sec:round} forces both compressed measurements to be projective with two active labels. Use Bob's coordinates to set $E_I=\I_2$ and $F_J=V$.

The selected $W$ must maximize \eqref{eq:phase}. It is invertible because $m(H)>0$. The active cross block $W\circ V$ has equal row norms and equal column norms, with nonzero off-diagonal inner products. Its leading left and right singular vectors have equal-modulus coordinates. Rephase the predictor columns and change Bob's coordinates again to make both vectors constant and positive with $E_I=\I_2$. Thus
\[
 \Re\tr((\overline V)^*W)=2\mu_2=\nuc W.
\]
By uniqueness of the maximizing polar factor, $\overline V=V_0$ where $W=V_0|W|$. In the chosen coordinates the normalized optimal state is, up to global phase,
\[
 \frac{\sum_{i\in I} e_i\otimes E_i+\sum_{j\in J} f_j\otimes F_j}
 {2\sqrt{1+\mu_2}} .
\]
Indeed these are the active Gram columns with equal coefficients, and the largest eigenvalue is simple. Tracing out Alice gives $[\I_2+\overline{(WW^*)^{1/2}}]/[2(1+\mu_2)]$. This proves \eqref{eq:spectrum}. Equal singular values require orthogonal rows, exactly the upper endpoint.
\end{proof}
\noindent All maximizing submatrices have the same singular values, since $\fn W^2=4/d$ and $|\det W|=2m(H)/d$. In particular, a maximally entangled qubit pair is strictly suboptimal for the Tao example. The maximizing Tao submatrix has singular values $1/\sqrt2$ and $1/\sqrt6$, giving reduced eigenvalues approximately $0.548$ and $0.452$. For Fourier at $d=6$ both reduced eigenvalues are $1/2$.

\pa{An exact value at the other end of the curve}
For an unbiased pair with $k=d-1$, any $k$-by-$k$ submatrix $W$ has singular values $1$ with multiplicity $d-2$ and $1/\sqrt d$ once. The square roots of $WW^*$ and $W^*W$ have constant diagonal $b=(d-2+1/\sqrt d)/(d-1)$, since the omitted column and row have constant modulus. Write $W=AB^*$ using the square roots of the singular values, so each row of $A,B$ has norm $\sqrt b$. This gives $\sch W\le b$. Indeed $W\circ V=L^*(V\otimes\I)R$ where $L,R$ send coordinate vectors to their tensor products with the conjugated rows of $A,B$, respectively. Each map has norm $\sqrt b$. Testing the polar factor gives equality. Thus $S_{d-1}=(1+b)/2$ in every dimension. This gives $S_3=11/12$ for every unbiased pair in dimension four, recovering the Walsh case of \cite[Lemma A.1]{rodgers}.

\secx{Stability of the overlap bound}\label{sec:stable}
The exact formula gives a quantitative test of how closely a pair of bases can approach the bound from the largest overlap. Recall that $c=\max |U_{ij}|$, $t=c\sqrt k$ and $M_k$ is the largest mean singular value of a $k$-by-$k$ submatrix.

\begin{thm}[Stability]\label{th:stable}
For any pair of bases and every $1\le k\le d$,
\begin{equation}
 \frac{t-M_k}{3}\le t-a_k\le t-M_k . \label{eq:stable}
\end{equation}
In particular, $a_k=t$ exactly when some $k$-by-$k$ submatrix has orthogonal rows and every entry in it has modulus $c$.
\end{thm}
\begin{proof}
Choose $W=U_{I,J}$ and a unitary $V$ with $\op{W\circ V}=\mu_k=a_k=:a>0$. Take leading unit singular vectors $x,y$ with $(W\circ V)y=ax$ and $(W\circ V)^*x=ay$. Every row and column of $W\circ V$ has Euclidean norm at most $c$. Hence $\|x\|_\infty,\|y\|_\infty\le c/a$. Trace duality against $\overline V$ now gives
\[
 a=|x^*(W\circ V)y|\le\nuc{\diag(\overline x)W\diag(y)}
 \le(c/a)^2\nuc W\le t^2 M_k/a^2 .
\]
Thus $t^2(t-M_k)\le t^3-a^3\le 3t^2(t-a)$. The other inequality follows from $M_k\le a$. Finally $\nuc W\le\sqrt k\fn W\le kt$, with equality throughout precisely when the singular values agree and every entry has modulus $c$.
\end{proof}

\noindent For mutually unbiased bases $t=\sqrt{k/d}$. There is a useful distance interpretation. Set
\[
 D_k=\min_{\substack{|I|=|J|=k\\V^*V=\I_k}}\fn{U_{I,J}/t-V}.
\]
Every rescaled submatrix has squared Frobenius norm $k$. Expanding the square and maximizing the real trace against $V$ by polar decomposition gives $D_k^2=2k(1-M_k/t)$. Equivalently,
\begin{equation}
 \frac{tD_k^2}{12k}\le\frac{1+t}{2}-S_k(U)\le\frac{tD_k^2}{4k}.
 \label{eq:distance}
\end{equation}
Thus a near-optimal score relative to the overlap bound requires a rescaled submatrix close to a unitary. Conversely, such a submatrix supplies a strategy. The distance is to the unitary group. No estimate of distance to the smaller set of normalized complex Hadamard matrices is assumed.

\pa{The constant for general bases}
The factor three is optimal if arbitrary pairs are allowed. Fix $k\ge2$, let $m=k-1$ and take $U=F_m\oplus F_N$ with $N\ge k$. Then $t=\sqrt{k/m}$ and $a_k=1$, since the common $m$-dimensional summand allows perfect prediction. As $N\to\infty$, $M_k\to m/k$. Indeed the part of any selected submatrix from $F_m$ has rank at most $m$ and operator norm at most one, and the whole block may be selected. The remaining entries contribute at most $k^{3/2}/\sqrt N$ in nuclear norm. Consequently
\[
 \lim_{N\to\infty}\frac{t-M_k}{t-a_k}=1+\sqrt{m/k}+m/k\longrightarrow 3
 \qquad(k\to\infty).
\]
Here $t>1$. This example does not settle sharpness for mutually unbiased pairs.

\secx{The size of the separation under tensor powers}\label{sec:scale}
Take $d=6^n$ with $n\ge1$. We compare two global basis choices and allow collective measurements on Bob's side. No product restriction is imposed on the shared state.

\pa{A fixed qubit predictor}
$F_6^{\otimes n}$ contains an order-two Hadamard block up to scale. The entries of $T^{\otimes n}$ retain cube-root phases and it contains a rescaled $F_3$. Thus the minimum Schmidt numbers are two and three, respectively, throughout
\[
 \frac12\left(1+\frac{1+\sqrt3}{2\sqrt d}\right)<s
 \le\frac12(1+\sqrt{2/d}) .
\]
The interval has width $[\sqrt2-(1+\sqrt3)/2]/(2\sqrt d)$, which tends to zero.

\pa{Growing caps}
Now set $k=2^n$ and $s=(1+\sqrt{k/d})/2$. Tensoring the two-by-two blocks shows the Fourier pair reaches $s$ at cap $k$. The overlap bound excludes every smaller cap. Let $K_n$ be the minimum Schmidt number reaching $s$ for the Tao pair.

\begin{prop}\label{prop:powers}
For all $n$, $K_n>2^n$, but $K_n/2^n\to1$. We have $K_n=2^n+1$ for $1\le n\le5$ and $65\le K_6\le66$.
\end{prop}
\begin{proof}
Orthogonality of two rows on $k$ chosen columns of $T^{\otimes n}$ requires a vanishing sum of $k$ cube roots of unity. Their multiplicities would be equal, impossible since $3\nmid k$. Theorem~\ref{th:stable} gives the strict inequality.

The matrix $\sqrt d\, T^{\otimes n}$ has Hadamard blocks of all orders $L=3^a6^b$ with $a,b$ nonnegative integers and $a+b\le n$. Use the order-three block, the entire order-six matrix, or a single entry in each factor. Thus $K_n\le L$ whenever $L\ge k$.

Write $\theta=\log_3 2$. For any $0<\epsilon<1$, irrationality gives a finite set of multiples $b\theta$ with $b\ge0$ meeting every open arc of length $\epsilon$ modulo one. Choose one just above $n\theta$ on the circle and set $a=\lceil n\theta-b(1+\theta)\rceil$. Since $b$ is bounded independently of $n$, eventually $a\ge0$ and $a+b\le n$. Thus $1\le L/k\le3^\epsilon$, proving the limit.

For a sharper finite bound, remove $r\le L/2$ rows and columns from an order-$L$ block. The retained matrix has $L-2r$ singular values $\sqrt L$ together with the singular values of the discarded $r$-by-$r$ corner. Indeed, partition the normalized block as $\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$, with $A$ retained. Compare $AA^*=\I-BB^*$ and $D^*D=\I-B^*B$. The unnormalized discarded corner has nuclear norm at least its Frobenius norm $r$. Hence $M_{L-r}$ in Theorem~\ref{th:reduction} gives
\[
 K_n\le L-r\quad\text{if}\quad (L-2r)\sqrt L+r\ge(L-r)\sqrt k .
\]
For $n=1,2,3,4$, respectively, take $(L,r)=(3,0),(6,1),(9,0),(18,1)$. Each gives $K_n\le k+1$. For $n=5$ the same estimate with $(36,2)$ gives only $K_5\le34$. Appendix~\ref{sec:fifth} constructs an order-33 block of mean singular value $\sqrt3(27+\sqrt{19}+\sqrt{21})/11>\sqrt{32}$ in the unnormalized fifth power. Theorem~\ref{th:reduction} gives $K_5\le33$. For $n=6$, the same construction with the whole Tao matrix in place of its order-three block multiplies the order by two and the mean singular value by $\sqrt2$. Fix the sixth factor at a single entry. The resulting order-66 block has mean singular value greater than $8$, giving $K_6\le66$.
\end{proof}

\secx{Changing the prediction task}\label{sec:tasks}
The assumptions of Theorem~\ref{th:reduction} have observable consequences. Biasing the choice of basis can make nonprojective measurements useful. Allowing several guesses can reveal the phase dependence without entanglement.

\begin{prop}[A strict advantage for biased choices]\label{prop:biased}
Let the bases be mutually unbiased, $t^2=k/d$, $\mu_k<t$ and $\alpha\ge\beta>0$, $\alpha+\beta=1$. General measurements on $\C^k$ beat every projective strategy on $\C^k$ for the score $\alpha p_e+\beta p_f$ whenever
\begin{equation}
 \frac{\beta}{\alpha}<\frac{t^2-\mu_k^2}{t^2(1-t^2)}.\label{eq:bias}
\end{equation}
\end{prop}
\begin{proof}
The best projective score is the value $\lambda$ of Section~\ref{sec:round}. For rank-one projectors this follows by taking a singular value decomposition of the active cross block in the weighted Gram matrix. Higher ranks cannot improve the score. Fix a pure state. In each nonzero projection choose a unit vector along the projection of the corresponding conditional vector, arbitrarily if it vanishes. This preserves every matching probability. Complete the chosen vectors to a basis and assign the remaining vectors to unused labels, which can only increase success. Here $d\ge k$. Classical postprocessing gives no advantage since a deterministic relabeling suffices by linearity.

Now use the state $k^{-1/2}\sum_{i=1}^k e_i\otimes|i\rangle$. Bob guesses the first setting perfectly. In the second setting his unnormalized conditional vectors $z_j=k^{-1/2}\sum_{i=1}^k\overline{U_{ij}}|i\rangle$ satisfy $\|z_j\|^2=1/d$ and $\sum_j z_j z_j^*=\I_k/k$. The effects $k z_j z_j^*$ therefore attain $p_f=k/d$. Write $q=\alpha+\beta t^2$. Since $q>\alpha$, it exceeds $\lambda$ precisely when $(q-\alpha)(q-\beta)>\alpha\beta\mu_k^2$. This is \eqref{eq:bias}, with $t<1$ since $\mu_d=1$.
\end{proof}
\noindent For Tao with $k=2$ and $(\alpha,\beta)=(0.95,0.05)$ this gives $96.667\%$ against a projective maximum of $96.613\%$. The comparison is on the same $k$-dimensional space. An enlarged space permits a projective dilation of the POVM.

Keeping this same state fixed, the advantage persists at equal priors. A projective measurement on $\C^k$ can report at most $k$ labels in the second setting. To attain $k/d$ it must report $k$ and match each selected conditional vector with certainty. This requires $k$ orthogonal conditional vectors, which would imply $\mu_k=t$ by Theorem~\ref{th:stable}. The first setting already has success one, so the loss in the second cannot be offset.

\pa{Lists of guesses}
Suppose a correct list earns one point and Bob can list two labels for $e$ and three for $f$. With a product state he can use fixed lists $I,J$. The optimum over the state is half the largest eigenvalue of $\sum_{i\in I}P_i+\sum_{j\in J}Q_j$. The Gram matrix of these basis vectors has identity diagonal blocks and cross block $U_{I,J}$, giving the optimum over lists
\[
 \tfrac12\left(1+\max_{|I|=2,\,|J|=3}\op{U_{I,J}}\right).
\]
See also \cite[Lemma~1]{prz}. For $F_6$ the rows $0,3$ and columns $0,2,4$ give norm one. For Tao the row ratios contain two copies of each cube root. Three ratios have maximum sum in modulus $\sqrt3$ by taking two equal and one different. The row Gram matrix has diagonal $3/6$ and maximal off-diagonal modulus $\sqrt3/6$. The two list scores are therefore $1$ and $(1+\sqrt{(3+\sqrt3)/6})/2\approx0.94404$, respectively.

\secx{What can be recovered from labeled scores?}\label{sec:recovery}
The unrestricted qubit score remembers just the largest chord in the Haagerup set. The same calculation gives more information if the experimenter can limit the labels that Bob is allowed to report.

For each pair of two-element sets $I,J$, announce the sets before preparation. Draw the basis uniformly after preparation as before. Bob must make \emph{one} guess in $I$ for the first basis or in $J$ for the second. All outcomes outside the allowed sets count as errors. Let $S_{I,J}$ be the optimum with Schmidt number at most two. Each pair of sets defines its own optimization, so the source can depend on $I,J$.

\begin{prop}[Recovery from labeled optima]\label{prop:recovery}
For an unbiased pair, write $I=\{i,i'\}$, $J=\{j,j'\}$ and $z=H_{ij}H_{i'j'}\overline{H_{ij'}H_{i'j}}$. Then
\[
 S_{I,J}=\frac12\left(1+\sqrt{\frac{1+|1-z|/2}{d}}\right).
\]
The full table indexed by $I,J$ determines $H$ up to row and column phases and simultaneous complex conjugation.
\end{prop}
\begin{proof}
Compress to a qubit, padding a rank-one state if necessary. For a fixed state each binary POVM can be chosen projective since the score is affine in its first effect and the extreme points of $0\le A\le\I$ are projections. If both measurements have two rank-one effects, the proof of Theorem~\ref{th:phase} gives the displayed optimum for this submatrix. If one measurement is deterministic, say $i$, its matching projection is $R=P_i\otimes\I$. For the other matching projection $D=\sum_{j\in J}Q_j\otimes L_j$ we have $RDR=R/d$ by unbiasedness. Thus $\op{RD}=1/\sqrt d$, and the same two-subspace Gram argument gives at most $(1+1/\sqrt d)/2$. This also covers two deterministic answers.

The score recovers $\Re z=1-|1-z|^2/2$ on each rectangle. Make the first row and column of $H$ equal to ones. Rectangles through the top left entry now give the real part of each entry and hence the absolute value of its imaginary part. For two entries $a,b$ in one row, rectangles using the first row give $\Re(a\overline b)$ and therefore $(\Im a)(\Im b)$. The same holds in any column.

Form a bipartite graph with row and column vertices and one edge per nonreal entry. The signs of the imaginary parts propagate through each connected component containing an edge, up to one common reversal. Take entries $a,b$ from two different such components. Their two crossed entries are real, hence known signs. The rectangle with $a,b$ on its diagonal gives $\Re(ab)$ after removing those signs. This fixes the relative reversal between components. Only global conjugation remains, and it preserves every score.
\end{proof}
\noindent This is an identification statement about an indexed collection of exact optima. In optical tomography, real parts of analogous phase products can be recovered from two-photon interference \cite[Eqs.~(6)--(7)]{laing}. Here they arise from the cost of restricting a predictor's allowed answers.

\secx{Relation to earlier work and open questions}
\pa{Prediction and entanglement}
Berta, Coles and Wehner relate entanglement-assisted guessing for complete sets of complementary measurements to recoverable entanglement fidelity \cite{bcw}. Li, Huber and Friis develop Schmidt number witnesses from correlations measured in arbitrary bases \cite{li}. In the steering setting, the measurements on Bob's side are unrestricted \cite{designolle,rodgers}. We use Rodgers's support reduction and overlap bound. Our question is how much of that bound can actually be attained for a specified pair when both the state and Bob's responses are optimized.

\pa{Distinguishing complementary measurements}
The white-noise threshold for joint measurability agrees across unbiased pairs of a fixed dimension \cite{noise}. Inequivalent larger families can differ in entanglement detection \cite{hies} and state estimation \cite{zhu,yan}. Even for pairs, support diagrams already distinguish the Fourier and Tao examples \cite{kd}. Our answer to the question in \cite[Problem~10.11]{mw} concerns the Schmidt number required for single-outcome prediction. The exact qubit formula gives a criterion for when this particular task distinguishes two pairs. Many inequivalent pairs can share the same extremal phase statistic.

\pa{Remaining questions}
For a fair choice the reduction to projective guesses holds at every Schmidt number. With unequal priors, Section~\ref{sec:round} gives a sufficient condition for equality and Proposition~\ref{prop:biased} gives a region of strict advantage. Where is the boundary? Another question is how the answer changes when Alice's marginal is prescribed. This can prevent the optimization over pure states in Section~\ref{sec:model}.

In the tensor family of Proposition~\ref{prop:powers}, is the excess $K_n-2^n$ always one? The first open case is whether $K_6$ equals 65 or 66. The relative excess tends to zero, which does not bound the absolute excess.

\pa{Computational checks}
The accompanying programs enumerate the dephased $BH(6,3)$ matrices and both list problems. A separate alternating optimization uses full positive effects on all labels. Across 32 starts for each of five instances, the best scores agreed with the formulas to the displayed precision in the supplement. Additional tests cover the deletion argument, phase recovery and the tensor bounds through $n=256$. An integer check verifies both blocks in Appendix~\ref{sec:fifth}. These finite tests support the algebra. The proofs above do not rely on numerical optimization.

\pa{Research context and acknowledgments}
The broader discrimination problem and a stronger column estimate appear separately in \cite{disc}. The present article proves the estimate needed for Theorem~\ref{th:reduction} directly.

The question arose from the role of a later measurement choice in predicting an outcome using a previously shared system. The state is independent of the setting. The results constrain resources at preparation and carry no implication that a later choice changes the past.

Ryan Werner Bastek directed the investigation and proposed the focus on measurement geometry. OpenAI's ChatGPT assisted extensively with the mathematical development, proof construction and checking, literature searches, computations and drafting. Reviews of earlier drafts by Anthropic's Claude Opus 5.6 suggested testing a uniform moment bound, comparing guessing rules and using a full Tao factor with the order-11 block to bound $K_6$.

\appendix
\secx{Blocks for the fifth and sixth tensor powers}\label{sec:fifth}
By Theorem~\ref{th:reduction}, an order-$m$ block of $(\sqrt6\,T)^{\otimes n}$ with mean singular value at least $\sqrt{2^n}$ gives $K_n\le m$. The same four factors yield blocks for $n=5$ and $n=6$.

\pa{The four-factor block}
Index the exponent matrix $A$ in Section~\ref{sec:example} from zero. Select these rows and columns of $(\sqrt6\,T)^{\otimes4}$ in the order shown, using one digit per factor.
\begin{center}
\small
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Rows & \texttt{0000 1000 0011 1201 0212 1212 2210 2112 3110 2121 3121}\\
Columns & \texttt{0000 0300 1030 1003 0005 3000 3053 3530 4035 4305 4350}\\
\bottomrule
\end{tabular}
\end{center}
Rephase row $i$ by $\omega^{p_i}$, with the digits of $p$ given by \texttt{00000010222}. For row words $r_i$ and column words $c_j$, the rephased block $W$ therefore has entries
\[
 W_{ij}=\omega^{p_i+\sum_{h=1}^4 A_{r_{ih},c_{jh}}}.
\]
Split the rows into consecutive groups of sizes $3,4,4$. Subtracting the displayed exponents for two distinct rows gives the following counts of residues modulo three across the eleven columns.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Row pair & Residue 0 & Residue 1 & Residue 2 & Inner product\\
\midrule
Same group & 5 & 3 & 3 & $2$\\
Different groups & 3 & 4 & 4 & $-1$\\
\bottomrule
\end{tabular}
\end{center}
These counts can be checked directly for the 55 pairs. Writing $J_m$ for the all-ones matrix of order $m$ gives $WW^*=9\I-J_{11}+3(J_3\oplus J_4\oplus J_4)$.

\pa{The singular values}
The eight directions with zero sum within each group have eigenvalue $9$. The difference of the two size-four group indicators has eigenvalue $21$. On the normalized indicators of the first three and last eight positions the remaining matrix is
\[
 \begin{pmatrix}15&-\sqrt{24}\\-\sqrt{24}&13\end{pmatrix},
 \qquad\text{with eigenvalues }9,19 .
\]
Thus $\nuc W=27+\sqrt{19}+\sqrt{21}$. Append each digit in $0,1,2$ to each row word and each digit in $0,3,5$ to each column word. This tensors $W$ with $\sqrt3 F_3$ up to row phases. The resulting mean singular value is
\[
 \frac{\sqrt3}{11}(27+\sqrt{19}+\sqrt{21})=5.65931456\ldots>\sqrt{32}.
\]
Indeed $\sqrt{19}>4.358$, $\sqrt{21}>4.582$ and $3(35.940)^2>32\cdot11^2$. The cube-root obstruction in Section~\ref{sec:scale} excludes 32, so $K_5=33$.

\pa{The sixth power}
Append $j0$ for $j=0,\ldots,5$ to each four-digit row and column word. This uses all of $\sqrt6\,T$ in factor five and entry $(0,0)$ in factor six. The order-66 block has mean singular value
\[
 \frac{\sqrt6}{11}(27+\sqrt{19}+\sqrt{21})=8.0034794\ldots>8 .
\]
This is $\sqrt2$ times the previous value. The obstruction at 64 gives $65\le K_6\le66$.
\end{document}